\documentclass[11pt,oneside]{amsart}
\usepackage[letterpaper,hmargin=.65in,vmargin=.585in]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype,xcolor,tikz,needspace,hyperref}
\definecolor{ink}{RGB}{22,66,109}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdftitle={A short counterexample to the first-order Vaught conjecture},
 pdfauthor={Nathanael L. Ackerman, Cameron E. Freer, Robin W. Knight}}
\newcommand{\N}{\mathbb N}

\newcommand{\wt}{\operatorname{wt}}
\newcommand{\head}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newtheoremstyle{result}{3pt}{3pt}{\itshape}{}{\bfseries}{.}{.5em}{}
\newtheoremstyle{term}{3pt}{3pt}{}{}{\bfseries}{.}{.5em}{}
\theoremstyle{result}
\newtheorem*{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{term}
\newtheorem{definition}[lemma]{Definition}
\title[The first-order Vaught conjecture]{A short counterexample to the first-order Vaught conjecture}
\author{Nathanael L. Ackerman}
\author{Cameron E. Freer}
\author{Robin W. Knight}
\ifdefined\StatementsOnly
  
  \RenewDocumentEnvironment{proof}{o +b}{}{}
\fi
\date{}
\newcommand{\affiliation}[3]{#1, #2, \href{mailto:#3}{\texttt{#3}}.\nopunct}
\thanks{\affiliation{N.\,L. Ackerman}{Harvard University, Cambridge, MA, USA}{nate@aleph0.net}}
\thanks{\affiliation{C.\,E. Freer}{Massachusetts Institute of Technology, Cambridge, MA, USA}{freer@mit.edu}}
\thanks{\affiliation{R.\,W. Knight}{University of Oxford, Oxford, UK}{knight@maths.ox.ac.uk}}
\begin{document}
\begin{abstract}
We give a short direct construction of a small decidable complete first-order theory of graphs
with exactly $\aleph_1$ many countable models up to isomorphism and no nonempty perfect
set of pairwise nonisomorphic countable models. This builds on a simplification of the Ackerman--Freer--Knight
counterexample to the infinitary Vaught conjecture, and on ideas from the transfer
argument that Conant, Freitag, Harrison-Trainor, and Terry developed to disprove
the first-order Vaught conjecture.
\end{abstract}
\maketitle
\vspace{-1.25\baselineskip}
\setlength{\abovedisplayskip}{5pt plus 1pt minus 1pt}
\setlength{\belowdisplayskip}{5pt plus 1pt minus 1pt}
\section{Introduction}
\begin{theorem}
There is a small decidable complete first-order theory of simple graphs
with exactly $\aleph_1$ many countable models up to isomorphism and no
nonempty perfect set of pairwise nonisomorphic models on~$\N$.
Every model has diameter three. The theory is model-complete and
has a computable $\forall\exists$~axiomatization.
Every homomorphism between models is an elementary embedding.
\end{theorem}

\subsection{Methodology}
GPT Astra 6.3 wrote most of this text under our direction. A human-written version will follow.

In~\cite{AFK} we disproved the infinitary Vaught conjecture, building on
Knight's earlier work~\cite{Kni02} and new ideas of ours, with extensive
assistance from AI (GPT up to Astra~6 and Claude up to Fable~5.1).
In the months since then, with AI (GPT up to Astra~6.3, Claude
up to Fable~5.2, and Gemini Neon), we have greatly simplified the construction.

Conant, Freitag, Harrison-Trainor, and Terry~\cite{CFHT} gave the first
disproof of the first-order Vaught conjecture. They proved that any
infinitary counterexample transfers to first-order logic, then applied this
to our example~\cite{AFK}. Combining ideas from their transfer argument
with our recent methods and further assistance from AI (Astra 6.3, Fable 5.2,
and Neon), we give a short, self-contained proof. The Lean proof of the main theorem,
checked by Comparator, is available at \url{https://github.com/cameronfreer/vc-simpler}.

\subsection{Summary}
We describe a first-order theory $T$ of graphs with adjacency as its only symbol.
Start with Henson's countable universal homogeneous triangle-free graph $H_3$.
Partition its vertices into countably many parts, each inducing a perfect matching,
so that each vertex has infinitely many neighbors in every other part.
For each part add a new vertex, its \emph{center}, adjacent precisely to its members.
Each matched pair now forms a triangle with its center.

The centers are precisely the vertices in two or more triangles. Our axioms
constrain the partition through patterns of edges between triangles.
These patterns define an auxiliary structure on the centers. Its theory $S$
uses relations of unbounded arity, all definable from adjacency without parameters.

$S$ describes a tree with marked nodes and a hypergraph at each level.
Each node at level $n+1$ specifies a partial map from the hyperedges at level $n$
to those at level $n+1$. Any two countable models are isomorphic
through each finite level, though the isomorphism may depend on the level.

There are arbitrarily long paths of marked nodes. Apart from countably many
isomorphism types, there is a unique infinite such path. Follow its maps.
Keep the hyperedges carried forever, identifying two when their images
coincide. The resulting points are the \emph{survivors}.

Every finite set of points lies in a finite \emph{block}. Each subset has
its own grade and a row of positive integers bounded by that grade.
In each round read the grade and row of the remaining subset of each block.
While grades are unbounded, delete points whose entries stay bounded across
blocks, recording each maximum as a departure time. Intersect at limits.
Stop when grades are bounded or no point leaves.

Every countable ordinal occurs as a stopping time, with at most countably many isomorphism types per ordinal. If two systems delete points in round $\beta$, a block match respecting deletion records
through $\beta$ extends over any finite enlargement on either side
if we require agreement only before $\beta$. This rules out a nonempty
perfect set of pairwise nonisomorphic models.
\newpage

\setlength{\abovedisplayskip}{4pt plus 1pt minus 1pt}
\setlength{\belowdisplayskip}{4pt plus 1pt minus 1pt}
\section{The construction}
\subsection{Background combinatorics}\label{blocks}
\begin{definition}[Blocks]\label{blockdef}
A \emph{block} consists of a finite set $F$ and the following data, subject to Definition~\ref{laws}.
\begin{enumerate}
\item An intersection-closed family of \emph{closed} subsets of
$F$ containing $\emptyset,F$ and all singletons. A closed subset
with the induced structure is a \emph{subblock}.
\item For every nonempty $B\subseteq F$, an integer $g(B)$ called its
\emph{grade} and a \emph{row} $e_B:B\to\N$ satisfying
\[
                     1\le e_B(x)\le g(B)\le |B|\qquad(x\in B).
\]
The grade can exceed every entry. Give $\emptyset$ grade zero and the empty row.
\end{enumerate}
An \emph{isomorphism} is a bijection preserving all data in both directions.
An \emph{embedding} is an isomorphism onto a subblock, called its \emph{image} or \emph{copy}.
An \emph{extension} of $A$ contains $A$ as a subblock.
\end{definition}

\begin{definition}[Reductions]
Write $B_A=B\cap A$ for the \emph{trace} on a closed set $A$.
For $W\subseteq B\subseteq F$, write $B\to W$ if every pair of closed sets $A\subseteq E\subseteq F$ satisfies
\[
          \bigl(g(B_A)=g(B_E)\bigr)\land(W_A=B_A)
                 \quad\Longrightarrow\quad W_E=B_E.
\]
Such a \emph{reduction} fixes the trace on $E$ if it fixes that on $A$ and their trace grades agree.
\end{definition}

Singletons have grade one, so a pair of grade one stays or disappears as a whole. A pair of grade two reduces to any subset.

\begin{definition}[Departure times and block laws]\label{laws}
On $B\subseteq F$ assign \emph{departure times} $r(x)\in\N_{>0}\cup\{\infty\}$, with
$\infty$ meaning no departure. Put $k=g(B)$. The set
$R_t=\{x\in B:r(x)\ge t\}$ consists of the points present just before
time $t$. The assignment is
\emph{legal} if
\[
 (r\wedge k)\in\{e_B,\text{constant }k\},\qquad
 B\to R_k\to R_{k+1}\to\cdots .
\]
The \emph{cap} $r\wedge k$ is the pointwise minimum. Both displayed
caps are \emph{permitted}. If any point departs before $k$, the cap must be $e_B$.
Entries below $k$ then give exact times and the others stay at least until $k$.

For each $B\subseteq F$ with $k=g(B)$ and closed $A$ (possibly $F$), require
\begin{enumerate}
\item[(i)] $g(B_A)\le k$ and $e_B|_{B_A}$ is legal on $B_A$ at grade $g(B_A)$.
If $g(B_A)=k$ then $e_B|_{B_A}=e_{B_A}$.
\item[(ii)] Every reduction $B_A\to R$ lifts to a reduction
$B\to W$ with $W_A=R$ and $g(W)=g(R)$.
\end{enumerate}
\end{definition}

\begin{definition}[Admissibility]\label{admit}
A block $F$ is \emph{admissible} if all proper subblocks are
admissible and for all subblocks $A\subseteq E\subsetneq F$ and
all admissible extensions $D$ of the \emph{root} $A$,
\[
  |D|<|E|\quad\text{and}\quad g(D)=g(A)
   \quad\Longrightarrow\quad
  \text{there is a copy of $D$ in $F$ fixing $A$ pointwise.}
\]
\end{definition}

\subsection{The theory}\label{language}
We first describe the auxiliary theory $S$. The graph axioms T1--T3
interpret $S$ on the centers. Triangles witness either truth value of each relation.

Use disjoint unary predicates for $I,N_n,V_n$ ($n\ge1$). Elements in none are \emph{unused}.
Code functions by graphs and constants by singletons. Relations respect the sorts below except for undefined outputs in S4.
\begin{center}
\begin{tabular}{@{}lll@{}}
Sort & Symbols & Role\\ \hline
$I$ & $<,t_0,t_1,\ldots$ & Order of thresholds\\
$N_n$ & $p_n,v_n,C_n$ & Tree nodes, similarity and mark\\
$V_n$ & $w_n,R_n$ & Vertices, weights and tables on hyperedges\\
$N_{n+1},V_n,V_{n+1}$ & $f_n$ & Transport of hyperedges by a node
\end{tabular}
\end{center}

\head{S1. Nodes}Let $(I,<)$ be a dense linear order without endpoints, with
$t_0<t_1<\cdots$. Nodes $N_n$ have parents $p_n:N_n\to N_{n-1}$
for $n>1$. On distinct pairs in $N_n$ take symmetric \emph{similarities}
$v_n\ge t_0$ in $I$, undefined on the diagonal but counted there as $\infty$. Require
\[
 v(x,z)\ge\min(v(x,y),v(y,z)),\qquad v(px,py)\ge v(x,y).
\]
Take an implicit root below level one. A \emph{ball} is an equivalence
class of $v_n\ge t$. Choose one such ball $C_n$ at $t_n$ as the \emph{mark}, requiring
$p[C_n]\subseteq C_{n-1}$ for $n>1$. A marked node and its ancestors form a \emph{marked path}.

\head{S2. Weights}All nodes at level $n$ share $V_n$. Distinct vertices
there have symmetric \emph{weights} $w_n$ in $\{t_0\}\cup(t_n,\infty)$,
undefined on the diagonal.
For a finite vertex set or edge family let $\wt$ be the maximum pair
weight on the vertices involved, or $t_0$ for fewer than two vertices.
Call the set or family \emph{light} if $\wt=t_0$.
The maps in S4 cannot increase weights. With cofinal constants any finite family
carried to level $m$ with $t_m$ above its original weight is light,
since all other weights exceed $t_m$.

\Needspace{7\baselineskip}
\head{S3. Edges and tables}For edges of size $\ell_n=n\cdot n!$ use $R_n(a_1,\ldots,a_n,u,v)$ of arity $n\ell_n+2$.
\begin{enumerate}
\item In a true instance the $a_i$ are lists of $\ell_n$ distinct vertices of
$V_n$ with light union, and $u,v\in\{t_1,\ldots,t_n\}$.
\item On each light set of at most $(n+1)\ell_n$ vertices require an
admissible block $F$ of at most $n$ distinct $\ell_n$-subsets as \emph{edges}. Its closed sets $A$ are exactly
$\{e\in F:e\subseteq U\}$ as $U$ ranges over vertex subsets. Require $\left|\bigcup A\right|=(n+1)!-(n+1-|A|)!$ for each such $A$.
\item On each such light set $R_n$ holds precisely for lists of edges $a_i$ with
$u=t_{g(B)}$, $v=t_{e_B(a_1)}$, where $B$ is the set listed.
Allow repetitions of edges and any order within each $a_i$.
\end{enumerate}
The bound covers every true $R_n$ instance and rules out $n+1$ edges with light union.
Test edges by $R_n(a,\ldots,a,t_1,t_1)$. Vary $a_1$ to recover the row.
A \emph{block at level $n$} is a light family containing all edges on its union.
By (2)--(3) it satisfies Definition~\ref{blockdef}. Intersections are common subblocks.

\head{S4. Maps}Each $z\in N_{n+1}$ maps level $n$ edges partially to
level $n+1$ by $f_n(z,a,y)$ of arity $1+\ell_n+\ell_{n+1}$.
Each edge $a$ has one output up to permutation, an edge $f_z(a)$ or,
exceptionally, $(z,\ldots,z)$ of length $\ell_{n+1}$ when $f_z(a)$ is undefined.
Include exactly the tuples obtained by independently permuting the two lists. On each block the domain is a subblock
mapped isomorphically onto a block. Require
$\wt(f_z(a),f_z(b))\le\wt(a,b)$ for edges in the domain.
Thus no family gains weight, as two edges suffice to cover any vertex pair.

\head{Finite diagrams}Through height $h\ge1$ retain $I$, $t_0,\ldots,t_h$,
the node and vertex sorts with their relations through level $h$,
and $f_n$ for $n<h$. A \emph{diagram of height $h$} is a finite
structure satisfying S1--S4 through $h$, omitting marks, density
and absence of endpoints. Levels may be empty. A subdiagram is induced and
\emph{closed} under constants, parents, similarities, weights and the
images under its nodes of all edges on its vertices. One upward pass
suffices since only images add vertices.

\head{S5. Extensions}For closed diagrams $P\subseteq Q$ of height $h$
using only the retained sorts and adding one node or vertex and possibly
order values, require
\[
 \forall\bar u\bar x\,
 \Bigl(\bigl(\theta_Q(\bar u)\land\delta_P(\bar x,\bar u|_P)\bigr)
       \ \longrightarrow\ \exists y\,\delta_Q(\bar x,y,\bar u)\Bigr).
\]
Here $\bar u$ enumerates all order elements of $Q$ in advance, even new ones, and $\theta_Q$ orders them among themselves and the constants.
The variables $\bar x,y$ list the old and new non-order elements. The
$\delta$'s are complete quantifier-free diagrams through $h$ without
marks, including inequalities and undefined images.
\head{T1. Triangles}Require symmetric irreflexive adjacency and the following rules for triangles.
\begin{enumerate}
\item Every vertex belongs to a triangle.
\item In each triangle exactly one vertex belongs to a second
triangle. Call this vertex its \emph{center} and the others its
\emph{tips}, \emph{partners} of one another.
\item Every edge incident to a center belongs to a triangle.
\end{enumerate}
Write $X$ for the centers (teal below). Between two triangles each
tip has at most one cross-edge since otherwise it would lie in two triangles. The
figure shows \emph{blank}, \emph{single} and \emph{double} pairs
according as zero, one or two edges join the tips.

\begin{center}
% Requires only \usepackage{tikz}. Each filled disc is an actual graph vertex.
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round,
        petal/.style={draw=black!78!blue,fill=blue!4,line width=.8pt},
        cross/.style={draw=orange!80!red!85!black,line width=1.5pt},
        owner/.style={circle,fill=teal!74!black,inner sep=2.9pt},
        tip/.style={circle,fill=black!78!blue,inner sep=2.1pt}]
  \foreach \i in {1,...,4}{
    \begin{scope}[shift={({3.65*(\i-1)},0)}]
      \coordinate (x\i) at (0,0);
      \foreach \s/\t in {-1/l,1/r}{
        \coordinate (\t\i a) at ({.90*\s}, .65);
        \coordinate (\t\i b) at ({.90*\s},-.65);
        \path[petal] (x\i)--(\t\i a)--(\t\i b)--cycle;
      }
    \end{scope}
  }
  \draw[cross] (r2a)--(l3a);
  \draw[cross] (r3a)--(l4a) (r3b)--(l4b);
  \foreach \i in {1,...,4}{
    \node[owner] at (x\i) {};
    \node[below=5pt,text=teal!70!black] at (x\i) {$x_{\i}$};
    \foreach \s in {l,r} \foreach \t in {a,b}
       \node[tip] at (\s\i\t) {};
  }
  \foreach \i/\j/\k in {1/2/0,2/3/1,3/4/2}
    \path (r\i a)--node[midway,above=4pt,font=\small\sffamily] {\k} (l\j a);
\end{tikzpicture}
\end{center}

\begin{definition}[Tests on the centers]\label{tests}
Effectively enumerate triples of an $S$-relation symbol, a truth
value and an equality pattern of its arguments. Computably assign the
\emph{tests} strictly increasing sizes $k\ge6$, each at least the number
of distinct arguments. For a tuple with the indicated equality
pattern, list its distinct entries in order of first occurrence.

\par\noindent\begin{minipage}[c]{.625\linewidth}
The test holds if there are $k$ triangles with distinct centers
starting with this list and satisfying these rules.
The single pairs must form the cycle $1,\ldots,k-3,1$ with paths
$1,k-2$ and $2,k-1,k$ attached. All other pairs must be double.
\end{minipage}\hfill\begin{minipage}[c]{.35\linewidth}
\centering
\begin{tikzpicture}[x=.77cm,y=.86cm,line cap=round,
  point/.style={circle,draw=black!78!blue,fill=white,minimum size=17pt,
                inner sep=1pt,font=\footnotesize},
  line width=1pt]
  \foreach \i/\x/\y in {1/0/.6,2/1.65/.6,3/1.65/-.6,4/0/-.6,
                          5/-1.65/.6,6/3.3/.6,7/4.95/.6}
    \coordinate (t\i) at (\x,\y);
  \draw[orange!80!red!85!black] (t5)--(t1)--(t2)--(t6)--(t7)
                                  (t2)--(t3)--(t4)--(t1);
  \foreach \i in {1,...,7} \node[point] at (t\i) {$\i$};
\end{tikzpicture}
\par\footnotesize Test of size seven. Each circle is a triangle. Drawn pairs are single, omitted pairs double.
\end{minipage}
\end{definition}

\head{T2. Interpretation}On each tuple of centers require exactly
one of the two tests for each relation of the appropriate arity and
equality pattern to hold. Interpret the relation by the positive
test. Include every axiom of $S$ interpreted on $X$, restricting
quantifiers to centers and keeping equality unchanged.

\head{T3. Extension by a triangle}Given finitely many triangles,
specify a center in $X$ for a new triangle and all adjacencies
between its two tips and the given tips. Require such a triangle if the tips remain triangle-free,
pairs at a common center remain blank, and every newly completed test
reports a true literal. Only tests of size at most the number of distinct
centers now present need checking.

\head{Finite graphs}Consider induced subgraphs of finite T1 graphs $H$ whose
centers inject into a single finite diagram including every level
tested in $H$. Some centers may lie outside the retained sorts. Mark the balls about a path to the
last level. Every test witnessed in $H$ must agree with this diagram.
We show that these graphs form the age of $T$ and that the weak
Fra\"iss\'e limit of this age satisfies $T$.
\ifdefined\StatementsOnly
\section{Lemmas for the main theorem}
\else
\section{Proof of the main theorem}
\fi
\subsection{Graph moves and finite levels}\label{graphmoves}
\begin{lemma}[Lifting a graph move]\label{triangles}
Each countable $S$-model has a unique countable graph presentation up to
isomorphism over its centers. Homomorphisms are embeddings inducing
$S$-embeddings. Match two finite unions of triangles isomorphically,
centers to centers. If there are $k$ centers, we can include a vertex $v$
whenever the match extends to its center (itself for a center) preserving all ambient
tests of size at most $k+1$. The graph has diameter three. In countable models the
tips over any infinite set of centers induce $H_3$.
\end{lemma}
\begin{proof}
T1 gives a triangle-free graph on the tips, inducing a matching at
each center and between distinct triangles. A test inside another must
contain the unique cycle of single pairs, fixing $k$. The tails of
lengths one and two distinguish positions 1 and 2, fixing the cycle's
orientation and hence every position.

Over a countable $S$-model dovetail T3 requests using its literals,
effectively for computable input. Leave outside pairs blank to avoid
unintended tests. Blank requests give infinitely many triangles per
center. T3 realizes each permitted finite diagram one triangle at a time.
For a true literal pad with fresh centers. Put one tip of each
triangle on each side of a bipartition. Between two triangles use
one or both crossing edges as required. The tips stay triangle-free
and only the intended test occurs.

Any new test pulls back to one on at most $k+1$ centers in the source,
so its literal holds in the target. T3 gives the extension. Back-and-forth lifts any $S$-isomorphism. Embeddings
preserve roles and witnesses of both signs, hence induce $S$-embeddings.

Given finitely many tips and an independent subset $A$ of them, request
a triangle at a fresh center. Among the given tips join one new tip to
exactly $A$ and the other to none. T3 applies since
every test position needs a double pair. This characterizes $H_3$ by
back-and-forth, also on restricting to infinitely many centers.
To join a single tip we may use any other center.
Thus centers have distance three and no pair is farther apart.

If nonadjacent tips $u,v$ map to an edge, their common neighbors map
to one vertex $c$ since each edge lies in at most one triangle. Take a
$5$-cycle of tips disjoint from and nonadjacent to $u,v$. For each cycle vertex $w$, the independent triple $u,v,w$ has a
common tip neighbor. Thus the cycle maps into
$c$'s neighborhood, a matching with possible isolates, hence bipartite.
Thus nonadjacency of tips is preserved. A tip seeing just one of two
distinct tips separates their images. Two triangles at a center remain
distinct, preserving roles and partners. A cross-edge cannot become
a partner edge by injectivity on tips and preservation of partners.
T3 gives such an edge between any two parts, so centers stay distinct.
Uniqueness of each tip's center reflects the remaining adjacencies.
\end{proof}

\begin{proposition}[Deleting partner edges]\label{partners}
Deleting the partner edges gives a triangle-free graph interdefinable
with the original. The resulting theory has model companion $\operatorname{Th}(H_3)$.
\end{proposition}
\begin{proof}
Every triangle loses its partner edge. Among distinct nonadjacent
pairs, two centers have no common neighbor, partners have just their
center, and all others have infinitely many by T3. Thus adding edges
exactly on distinct nonadjacent pairs with one common neighbor
inverts deletion in every model of the resulting theory.
Over distinct fresh centers T3 realizes any finite triangle-free
graph on tips. Hence the universal theory is that of $H_3$,
whose theory is model-complete by homogeneity in a finite
relational language.
\end{proof}

\begin{lemma}[Finite levels]\label{levels}
Both $S$ and $T$ are complete, decidable and model-complete with computable
$\forall\exists$ axiomatizations. Every homomorphism of
$T$-models is elementary. Every countable order with constants as in S1
is the order sort of an $S$-model. Through each finite level any two
countable $S$-models are isomorphic. Given an embedding of the full
models, the isomorphism can agree with it on any finite set.
\end{lemma}
\begin{proof}
Recursion on size decides admissibility, so we can enumerate diagrams.
Require order and function witnesses, including undefined outputs, and a
member of each mark. The other local checks are universal. Two triangles
certify a center and its tips. Forbid conflicts universally. For either sign
in S1--S5 and T3 use existential tests, quantifying hypothesis witnesses universally.

Fix effective variable and clause orders, retaining level predicates and
thresholds. S3--S4 bound the local checks at each level.
For an input of length $l$ read the possible symbols directly in $S$,
or in $T$ from the finitely many tests of size at most $l$.
S5 names every diagram element, including $t_0,\ldots,t_h$, and T3 names
every given triangle. Thus $l$ bounds the sizes of diagrams and requests.
Generate the finitely many candidates and compare.

Every admissible block of size at most $n$ has an S3 representation,
unique up to permutation of the vertices in its union. Pad to $(n+1)!$ vertices. The \emph{absence set}
$A_v$ of edges missing vertex $v$ is the subblock obtained by deleting $v$.
For each subblock $A$ exactly $(m+1)!$ vertices must satisfy $A\subseteq A_v$,
where $m=n-|A|$. Determine the multiplicities by downward subtraction.
Every larger subblock above $A$ contains the closure of $A\cup\{x\}$ for
some $x\notin A$. There are at most $m$ choices, each accounting for at most
$m!$ vertices. Thus each multiplicity is positive. Deleting a vertex realizes
each proper subblock, and arbitrary vertex restrictions give intersections.

S5 realizes any finite closed unmarked extension in the retained sorts. Add order values first, vertices
in decreasing level order, then nodes in increasing level order.
Thus images and parents are available.
Over the given order interleave all unmarked requests with their
parameters, adding every order element and raising the height
by empty levels. For a new vertex give its pairs with outside vertices
one weight above all current and requested values. Keep only the prescribed
new edges, tables and defined images. Thus every light union involving
the vertex lies in the request, and the large weight bounds image weights
for mixed pairs.

For a new node $x$, define its map only as requested. For each
outside node $y$ at that level put
\[
 v(x,y)=\max\bigl(\{t_0\}\cup
 \{\min(v(x,z),v(z,y)):z\in P\text{ at that level}\}\bigr).
\]
This joins equivalence classes at each threshold above $t_0$ via the
base $P$, respecting parents. For a node and block on opposite sides,
the map acts only through the subblock on vertices in $P$, preserving S4.

S5 supplies a first node and successive children. Mark the $t_n$-ball
about the resulting node at each level $n$. The parent inequality gives S1 and S5 ignores marks.

Through height $h$ match orders preserving $t_0,\ldots,t_h$.
Match elements outside the retained sorts freely. Start by matching a
path to $C_h$, so that similarities determine the marks. S5 then
gives back-and-forth. To respect a given embedding start instead
with the closure of the tuple and path, closed also in the target
since even undefined images are witnessed. Every $S$-formula uses finitely many levels.

The same construction proves the age description. Embed a finite diagram starting at
its path, using density for the order and higher nodes for unused
centers, then apply T3. Conversely, complete the tips to triangles, give each center at least two
triangles and close the centers through the levels tested with a path to the last mark.
Given a graph embedding, cover a tuple of length $k$ by at most $k$ triangles
and match them to their images. For quantifier rank $r$ choose the isomorphism
above agreeing on their centers through all levels tested by at most $k+r$
triangles. Each move adds at most one triangle, so Lemma~\ref{triangles}
gives $r$ moves. Downward L\"owenheim--Skolem
for pairs suffices for arbitrary cardinalities. Now apply Lemma~\ref{triangles}
to homomorphisms. Completeness gives decidability by proof search.
\end{proof}

\begin{corollary}
$T$ is a model-complete core with effective elimination to existential positive formulas.
\end{corollary}
\begin{proof}
If $\bar b$ satisfies
all existential positive formulas true of $\bar a$, compactness of the
positive diagram gives a homomorphism into an elementary extension
of the second model sending $\bar a$ to $\bar b$. Hence their types agree. Compactness gives
the equivalents, found by proof search.
\end{proof}

\subsection{Paths and systems}
\head{Copying a path}Through height $h$ a path $z$ can be copied at any
threshold $d\in I$, $d\ge t_0$, over any finite diagram containing it.
Give each copy $w_i$ no defined images on the selected edges and put
$v(w_i,y)=\min\{d,v(z_i,y)\}$ for old nodes $y$. At thresholds at most $d$, $w_i$ joins
the class of $z_i$. Above $d$ its class is a singleton. This respects parents,
so S5 applies.

Call a node \emph{near} if it belongs to every projection of a marked
ball to its level, including that ball itself. At level $i\le m$ the
projection of $C_m$ is the full $t_m$-ball about $z_i$, the level-$i$
ancestor of any $z\in C_m$.
Indeed the parent inequality gives inclusion and S5 supplies successive
children at similarity $t_m$ to the path from any other point in the
ball. A level is \emph{near} if it contains a near node. The projections
decrease, so the near levels form an initial segment. If the constants are cofinal, each has at most one near node.
\begin{lemma}[The exceptional models]\label{exceptional}
Unless the constants are cofinal and every level is near, the order, near levels
and number of unused elements determine the countable model up to
isomorphism. There are only countably many such models up to isomorphism.
Both theories are \emph{small}, i.e., have countably many complete
types over $\emptyset$ in each finite arity.
\end{lemma}
\begin{proof}
Match intervals between constants. The upper bounds $U$ of all constants are empty
or form a final segment with or without a least element. Over this order match closed
diagrams preserving $r(y)$, the similarity to any member of the first
projection omitting $y$, or $\infty$ for near nodes. By the similarity
inequality a finite $r$ persists at every later projection. For
$U=\emptyset$ match the finite near path at the outset.

For an enlargement through $h$ choose $m>h$ with $t_m$ above all
finite $r$ involved. On each side take a path $z$ to $C_m$.
If some level $i\le h$ is near, choose $z_i$ near for the largest such $i$.
Copy both paths through $h$ at $d=t_m$ if $U=\emptyset$. Otherwise take $d\in U$
no larger than any finite similarity between a selected near node
and the corresponding $z_i$ on either side, all upper bounds.
Close temporarily with $z$, retaining only the copy $w$ afterwards. Its similarities
on the diagrams are $\min(d,r(y))$. Match the copies and apply S5.
Values below $t_m$ recover finite $r$ since $w_i$ lies in the projection.
For $d\in U$ similarity at least $d$ to $w_i$ preserves nearness.
When $U=\emptyset$ we already matched all near nodes. Drop $w$ and alternate.

Compactness and downward L\"owenheim--Skolem realize every type in
a countable model with $U\ne\emptyset$. These countably many models,
also on lifting by Lemma~\ref{triangles}, realize only countably many types.
\end{proof}

\begin{proposition}[The prime model]\label{prime}
$T$ has a computable prime model, the weak Fra\"iss\'e limit of a decidable age without cofinal amalgamation.
\end{proposition}
\begin{proof}
Run the unmarked construction of Lemma~\ref{levels} effectively over
$\mathbb Q$ with $t_i=i$ and no unused elements. Each atomic fact is fixed
once its tuple and levels appear. Start at any level-one
node and mark its $t_1$-ball. Copy the path through $i$ at $t_i$ over the
first $i$ level-one nodes and continue by a child to define $C_{i+1}$.
Earlier marks persist but these $i$ nodes miss the new projection.
Thus no node is near. Membership in $C_i$ is decidable once stage $i$ is reached.

To witness a tuple's orbit, complete each tip to its triangle and witness
each center by two triangles. Close the centers through their levels. Choose $m$ above these levels with
$t_m$ above all order values and scores $r(y)$ so far. Include a path $z$ to $C_m$,
the values $r(y)=v_i(y,z_i)$ for the selected $y\in N_i$, and their order
diagram with the old values and $t_0,\ldots,t_m$. Certify literals by tests. By the back-and-forth in
Lemmas~\ref{exceptional} and~\ref{triangles}, any copy agrees on the
tuple with an automorphism. By completeness the existential diagram
isolates the type, so the model is atomic and prime. Naming these orbit
relations gives an ultrahomogeneous expansion.

This extension of each finite set to an orbit witness is the weak
Fra\"iss\'e limit property. Embed two extensions of the witness in the prime model. An automorphism
makes the embeddings agree on the original set.
The age is decidable by testing existential diagrams in $T$.

For failure of cofinal amalgamation start with a witness to $C_1$.
Realize any finite enlargement $B$, completing each tip to its triangle.
Among these centers take a marked $x\in C_n$ of highest level.
Fix the unmarked structure and all marks through $n$. Place the next
ball over $x$ or over a sibling at similarity $t_n$. In each case S5 gives
a child at similarity $t_0$ to every level-$(n+1)$ ancestor of a selected
higher node, including nodes at that level. Continue by children.
No selected center changes marked status, so the tests still agree and
T3 copies these triangles into either new graph presentation. Witness both choices by finite tests.
An amalgam over $B$ identifies the two copies of $x$, even if supplied
for a tip, since the tip determines its center. The parents of the
marked children would then have similarity $t_n$ and at least $t_{n+1}$.
\end{proof}
\begin{definition}[Survivors and systems]
A \emph{path model} has cofinal constants and a near node at every level.
The near nodes form its unique infinite marked path. Follow
edges along its maps, keeping those carried forever and identifying
eventual equals. Call the resulting classes \emph{survivors}. A block carried isomorphically forever is
\emph{stable}. A \emph{system} is a family of admissible blocks closed under subblocks,
agreeing on intersections, which must be subblocks of both. Each finite set must have a \emph{cover}, a block containing it.
\end{definition}

\begin{proposition}[The level-one type]
In $S$ and on the centers in $T$, the level-one edges $E(x)\equiv R_1(x,t_1,t_1)$
realize a single isolated $1$-type. In countable models $(x\ne y)\land (w_1(x,y)\le t_2)$
defines the Rado graph on $E$.
\end{proposition}
\begin{proof}
For any $h$, copy a path to $C_h$ at $t_h$ with maps undefined on $x$. Keeping only
$x$, the copy and the thresholds gives the same closed diagram for each
$x$, so apply Lemmas~\ref{levels} and~\ref{triangles}. By S3 no pair in $E$ is light.
Use $t_2,t_3$ as order parameters in S5 at height one. A new point can have
weights $t_2$ and $t_3$ to any two disjoint finite sets, giving the required
neighbors and nonneighbors.
\end{proof}

\begin{lemma}[Survival]\label{stable}
Stable blocks give a system on the surviving points. In any countable
unmarked model with cofinal constants one can choose marks realizing
any prescribed countable system.
\end{lemma}
\begin{proof}
Close a finite set with the path. Above its last level take the
defined images and all edges on their vertex union, adding no vertices.
By S2 and S4 the weights decrease weakly, eventually reaching $t_0$
by cofinality. From then on each domain subblock maps onto a block
already closed on its vertices. Sizes decrease weakly, so the maps
eventually become isomorphisms. Thus every finite set of survivors
has a stable cover. Subblocks stay stable. For intersections take
a level after all common classes have merged and intersect there.

Each $f_z$ is onto with infinite fibers. Through level $n+1$ select
just $z\in N_{n+1}$, its ancestors, an output edge and the constants. Request
arbitrarily many disjoint light input edges mapping to it with weight
$t_{n+1}$ across edges. S5 applies since new blocks are singletons.
Thus every survivor has a representative at level one.

Exhaust the prescribed system by blocks $B_n$ increasing slowly
enough that $|B_n|\le n$. Enumerate level-one edges (single vertices).
Start a path with $B_1$. Through $n$ select just the path, $B_n$ and
the current image of the $n$th edge if defined, closing under order
values. Request a child and a fresh light $B_{n+1}$ carrying just
$B_n$ by inclusion, undefined on all other selected edges. This respects S4 since $B_n$ meets every block
in a subblock. Mark the balls about this path. The $n$th edge can survive only if its image at step $n$ belongs to
$B_n$. Every survivor has such a representative. Thus the persistent
$B_n$ exhaust the system.
\end{proof}

Call a closed diagram in the retained sorts containing the path through its height a \emph{cut} if its last level
contains just the path node and the vertices of a stable block (the \emph{end block}).
A \emph{match} of cuts is a diagram isomorphism respecting the paths and a fixed order isomorphism, hence the marks.

\begin{lemma}[Matching]\label{match}
Suppose cuts in countable path models are matched with end blocks
$B,B'$. Enlarge the first to include any finite set in the named sorts,
obtaining end block $D$. Every embedding of $D$ into the other system
extending the given match of $B$ with $B'$ lifts to a cut match, possibly at a
higher level. Thus system isomorphisms lift to model isomorphisms for equal unused counts.
\end{lemma}
\begin{proof}
Close with the path until stabilization as above. Continue the two
old cuts with just the path and images of their end blocks to a level
where the desired extension is represented and old representatives
have merged with the prescribed ones. Include the enlarged blocks
there. This is closed since preimages are never required. Match vertices
by S3 uniqueness, independently at each new level, using the entire
enlarged block at the last. Maps specify only edge images, so these
choices agree. Copy the rest by S5. Alternate to lift an isomorphism,
matching unused elements freely.
\end{proof}

\head{Orbits on the level-one type}In a countable path model two level-one edges are automorphic exactly
when they die at the same step or both survive and represent points in the same
orbit of the system.
Necessity follows by uniqueness of the path. Conversely, follow both edges until
they die, or stop at level one if they survive. The path, single edges and thresholds give
matching cuts with empty or singleton end blocks.
Lift the identity or the prescribed system automorphism by Lemmas~\ref{match}
and~\ref{triangles}. Every finite lifetime occurs since S5 supplies an edge where
the next map is undefined and earlier maps are onto. Thus this one isolated type
contains infinitely many orbits.

\subsection{Deletion, counting and thinness}
\begin{lemma}[Restriction and lifting]\label{lift}
Reductions compose and restrict to subblocks. A legal assignment dominates the row
and restricts to a legal assignment on every subblock. For a legal assignment on $B_A$,
every permitted cap on $B$ agreeing with it through $k=g(B)$ gives a
legal extension with that cap and $g(R_\infty)=g(R_\infty\cap A)$,
where $R_\infty=\{x\in B:r(x)=\infty\}$. If $g(B_A)=k$ a cap always exists.
\end{lemma}
\begin{proof}
If the smaller trace is unchanged at the end, it was fixed at each
step. The larger trace of equal grade therefore stays fixed step by
step. For restriction intersect the two testing sets with the subblock.
A permitted cap dominates the row and restricts legally by (i) or
constancy, giving all tests through $k$. Thereafter restrict reductions. Truncation
at any bound at least $k$ just empties later thresholds. Thus (i)
composes through nested subblocks, as does (ii) by successive lifts.

At equal grades (i) extends either permitted cap. Start at the set of cap entries
equal to $k$, reached by a reduction by (i) or identity. Lift the
successive trace thresholds above $k$ by (ii), including the first
even if unchanged. Once they stabilize repeat the last lift.
Keep entries below $k$ and assign each other point the last time it
reaches, or $\infty$ if it remains. The last lift gives equal grades.
\end{proof}

Fix a countable linear order $J$. Give some points \emph{labels}
$(\beta,d)\in J\times\N_{>0}$, giving their round and departure time. In each round require legality on
the points without earlier labels, using $\infty$ for those staying.
A round used by a label is \emph{occupied}. Write $T_C$ for the block's
unlabelled points, $H_C=g(T_C)$ and $e_C^*=e_{T_C}$. These labels are
provisional. For any initial segment we may retain just its labels
and recompute $T_C,H_C,e_C^*$. If
$g(D)=g(A)$ for a subblock $A$ of $D$, lift its occupied rounds in
order by Lemma~\ref{lift}. Each lift leaves equal grades for the next,
so the labels extend with $H_D=H_A$ and no new rounds.

\begin{lemma}[Admissible amalgamation]\label{join}
Admissible labelled blocks $C,D$ agreeing on their intersection,
a common subblock $A$, extend to an admissible $F$ without new
rounds and with $H_F=H_C=H$ in two cases.

\noindent (a) $H_D=H_A$.

\noindent (b) $H>H_D$ and we prescribe $e_F^*|_{T_D}=s\le H$, legal on
$T_D$ and agreeing with $e_C^*$ on $T_A$. If $e_C^*\equiv H$, require
$s\equiv H$.

If $H_F$ is left free, amalgamation is always possible.
\end{lemma}
\begin{proof}
For nested blocks take the larger. Otherwise keep the inherited
subblocks on $C\cup D$ and adjoin the whole, postponing admissibility.
By composition it suffices to check (i),(ii) for the sides and the
whole. Write $T=T_C\cup T_D$. On each $B\subseteq C\cup D$ let
$a,c,d$ be the grades of $B_A,B_C,B_D$ and put
\[
       k=g(B)=\max(c,d)+\mathbf1_{\{B\ne T,\ a<\min(c,d)\}} .
\]
This agrees with inherited grades. Only a subset meeting both sides
outside $A$ can need the extra unit, so $k\le|B|$.
In both cases $g(T)=H$.

\head{Reductions}Off $T$, and at $T$ in (a), $k=c$ iff $a=d$,
and symmetrically. Thus reductions are exactly simultaneous reductions
on the sides. Indeed, if $k=c$, fixing $B_C$ fixes $B_A$ and hence $B_D$.
Tests from smaller subblocks to the whole factor through a side.
At $T$ in (b) a strict reduction must also shrink the sole full-grade side $T_C$.

For (ii) lift the requested trace on the overlap to the other side.
The lift has the overlap grade, so the union has the requested target's grade.
In (b) lift the identity reduction of $T_C$ by the identity on $T$. If a lift from $D$ fixed $T_C$,
it would fix $T_A$, giving $H=H_A$ by the lift equality, yet $H_A\le H_D<H$.

\head{Rows}Keep all inherited rows. On a $B$ meeting both sides outside $A$ choose entries bounded by $k$, legal on both
sides and agreeing with each side of grade $k$. If an occupied round
starts on $B$ and has a departure before $k$, use its cap, legal on each trace by truncation. There is at most one such round. Reducing to the points whose capped entries equal $k$
is legal on each trace and strict on the union, hence shrinks
each side of grade $k$ since $B\ne T$. On each such side the early departure forces its row.

Otherwise use the prescribed row $e_C^*\cup s$ at $T$ in (b).
In all other cases use constant $k$ if $c,d<k$. If $k=c$,
use the $C$ row and lift its restriction to the overlap across $B_D$
by $d=a$ and Lemma~\ref{lift}, truncating at $k$. Argue symmetrically
for $k=d$. If $c=d=k$, unite the rows, which agree on the overlap.

On either side, legality of the row there gives a reduction to its
entries equal to $k$, by composing reductions through that threshold.
At $T$ in (b) the condition on $s$ ensures that a strict reduction to
this set shrinks $T_C$. This proves (i) also on the whole.
Labelled rounds stay legal since none reduces $T$ strictly.

\head{Completion}The union satisfies the block laws but may fail admissibility.
For each retained proper subblock $E$ attach fresh
copies for all nontrivial admissibility requests, finitely many up to
isomorphism. Lift the root labels as above and apply the union
construction in (a) over that root. This keeps the final grade, hence the old final row by (i). Process sizes downwards, starting with
$C,D$ and their subblocks. Each new copy and its subblocks are
smaller than $E$, so this ends.

Retain grades and rows on every subset, but remove intermediate unions
from the family of closed sets.
Intersections stay closed since each copy meets the previous set
in its root. Within a retained proper subblock the reduction tests
are unchanged by intersection. On the whole, dropping tests only adds reductions, so old legal rows
and lifts from proper subblocks still work.
All proper subblocks are now admissible with their requests met.

In general let all remaining points depart together above both
grades in a temporary last round. Apply (a) at grade zero and erase that round.
\end{proof}

\head{Deletion}Times on a system are legal if legal on the remaining points of
every block. With the retained labels fixed, grades and individual row entries
can only increase on passing to larger blocks by (i) and Lemma~\ref{lift}.
Put $K=\sup_C H_C$ and
$b(x)=\sup_{C\ni x} e_C^*(x)$ on remaining points. We now label a countably
infinite system canonically. At stage $\xi$ retain the labels from earlier
stages and write $b_\xi$ for the resulting $b$.
If $K=\infty$ and some $b(x)$ is finite,
label every such $x$ by $(\xi,b(x))$. Otherwise stop. At limits unite
the labels. The stopping ordinal, or \emph{height}, is countable since
every earlier round removes a point.

\begin{lemma}[One departure]\label{low}
The times $b$ are legal. For $K=\infty$, any legal assignment finite somewhere equals $b$.
\end{lemma}
\begin{proof}
By directedness and monotonicity every finite truncation of $b$
on a block agrees with a larger row through that cutoff. This suffices
for each cap and threshold test. Any legal $r$ dominates all rows,
so $b\le r$. For $K=\infty$, if $r(x)<\infty$ and $b(y)<r(y)$, take a common cover
of grade $H>\max\{r(x),b(y)\}$. The early departure of $x$ forces
entry $(r(y)\wedge H)>b(y)$ at $y$, impossible.
\end{proof}

\begin{lemma}[Copying at a stage]\label{copy}
In a countably infinite system retain the labels before $\xi$, where
$\xi$ is at most the height. Let $D$ be an admissible extension of a block $A$
with legal labels before $\xi$ agreeing on $A$. Put $j=H_D$. A copy fixing
$A$ and preserving labels and their absence exists
if (a) $j=H_A$ or (b) $K=\infty$ and $(b|_{T_A}\wedge j)\in
\{e_D^*|_{T_A},\text{constant }j\}$. For $K=\infty$ the cap
condition is necessary.
\end{lemma}
\begin{proof}
Prove (a) by induction on $\xi$. If $D$ has no labels, take
successive covers of $A$, the first larger than $D$, the second
strictly larger still. Admissibility gives the copy. A first departure on this copy before $\xi$ would fix $A$ and shrink $D$,
contrary to equality of grades.

Otherwise save the times $r$ of the last occupied round $\beta$ of $D$.
In $D$ and the system retain only labels before $\beta$.
Cover $A$ and a point $x$ departing in round $\beta$ by $C$ of grade
$H$ above $b_\beta(x)$, all finite times of $r$ and the grade of $D$'s
remainder after erasure. Since $x$ forces $e_C^*=b_\beta|_{T_C}\wedge H$,
$r\wedge H$ agrees on the root. Prescribe it by Lemma~\ref{join}(b).
The amalgam has final grade $H_C$ and only earlier labels, so copy it over
$C$ by induction. Again $x$ forces the cap, so the points of $D$
with finite $r$ leave at their assigned times. At threshold $H$ precisely the original $T_D$ remains in $D$.
Its grade equals that of $T_A$ by (a). This trace stays fixed for
the rest of round $\beta$ and up to $\xi$, so no further point of $D$ leaves.

For (b) take a cover $C$ of $A$ of grade $H>j$ with
$(e_C^*|_{T_A}\wedge j)=(b|_{T_A}\wedge j)$, possible by monotonicity.
Lift $e_C^*|_{T_A}$ over $T_D$ with the given cap by Lemma~\ref{lift}
and truncate at $H$. If $e_C^*\equiv H$, use constant $H$ instead.
Prescribe the result in Lemma~\ref{join}(b) and apply (a) over $C$.
Conversely the restriction of $b$ to any actual copy gives the cap
by Lemma~\ref{low}.
\end{proof}

\begin{corollary}[Counting and matching]\label{move}
Apart from countably many isomorphism types, countable models have
infinite systems, with only countably many isomorphism types per height. Graphs with infinite systems of heights at least
$\xi$ and equal unused counts agree to back-and-forth depth $\xi$.
\end{corollary}
\begin{proof}
At a fixed height, if $K=\infty$ then $b\equiv\infty$ at the stop.
The constant cap gives back-and-forth from the empty match by
Lemma~\ref{copy}(b). For finite $K$ a labelled block attaining $K$ determines the
system up to isomorphism. Every enlargement still has grade $K$, so
Lemma~\ref{copy}(a) extends the match in either direction. At a fixed
countable height there are only countably many such blocks. Lift by Lemmas~\ref{match} and~\ref{triangles}
for each unused count. Finite systems and Lemma~\ref{exceptional}
give the exceptions.

At depth $\xi$, for every $\beta<\xi$ we must extend over any one vertex
on either side to depth $\beta$. Match cuts preserving end-block labels before $\xi$,
unused centers freely, and whole triangles over matched centers.
Start with paths and empty end blocks. For $\beta<\xi$ both systems have $K=\infty$ at
$\beta$. On any enlarged source block, legality of $b_\beta$ gives
the cap in Lemma~\ref{copy}(b). The matched root has the same $b_\beta$ in the target
since on points still present at $\beta$, $b_\beta$ is $d$ for a label
$(\beta,d)$ and $\infty$ otherwise. Hence we can copy the enlargement in either direction
preserving labels before $\beta$. Lemma~\ref{match} thus includes
the desired center. All tests agree since orders match with all
constants and higher sorts are absent. Lemma~\ref{triangles} adds
the vertex at depth $\beta$.
\end{proof}

\begin{lemma}[Generic systems]\label{heights}
For every countable linear order $J$ there is a countable graph
$G(J)\models T$ whose system has height the order type of
$\mathrm{WF}(J)$, the largest well-ordered initial segment of $J$.
These graphs embed elementarily into one another. Two are isomorphic
exactly when these order types agree.
\end{lemma}
\begin{proof}
Let $U_J$ be the Fra\"iss\'e limit of admissible $J$-labelled
blocks under subblock embeddings preserving labels and their absence.
Starting empty, dovetail all labelled extensions over existing subblocks
using Lemma~\ref{join}. Back-and-forth gives uniqueness. Use this
system without labels for $G(J)$, with cofinal constants and no unused
centers (Lemmas~\ref{triangles}, \ref{stable} and~\ref{match}).

Erasing labels outside an initial segment $I$ gives $U_I$ precisely
when $J\setminus I$ has no least element. Indeed, in a nonempty such tail
choose a round earlier than all tail labels on the finite root.
On any requested $I$-extension lift that round's all-$\infty$ root
times with constant cap (Lemma~\ref{lift}). The remaining grades now agree. Lift the later occupied root rounds in order and realize
the result in $U_J$.

On the unlabelled remainder of $U_I$ we have $b\equiv K=\infty$.
Over each unlabelled singleton take arbitrarily large unlabelled
blocks with only singletons, the empty set and the whole closed and $e_B\equiv g(B)=|B|$.
All reductions are allowed. Proper subblocks have size at most one,
so admissibility requires no further copies.
In contrast, if the tail starts at $\beta$, a singleton labelled
$(\beta,1)$ has $b=1$ by legality on every cover.

Take $I=\mathrm{WF}(J)$. Erasing the tail gives $U_I$. At each $\beta\in I$
unlabelled blocks give $K=\infty$ and a singleton labelled $(\beta,1)$
witnesses a departure. By induction Lemma~\ref{low} recovers exactly the
labels in $I$. On the remainder $b\equiv\infty$, so deletion stops.
Isomorphic well-founded parts give isomorphic unlabelled systems and hence
isomorphic graphs by Lemmas~\ref{match} and~\ref{triangles}.

Leave the entire source system unlabelled and embed it block by block
into the target limit. Extending only on the source side in Lemmas~\ref{match}
and~\ref{triangles} gives a graph embedding, elementary by model-completeness.
\end{proof}

No $G(J)$ is prime. Its infinite marked path gives near nodes, absent in the prime model.

\begin{lemma}[Thinness]\label{compact}
No nonempty perfect family of models is pairwise nonisomorphic.
\end{lemma}
\begin{proof}
By \emph{perfect} we mean closed in the model space on $\N$ and without isolated points. Basic open sets specify finite adjacency data. The $\forall\exists$ axioms make the model space $G_\delta$, so a
counterexample contains a Cantor set $P$. By Corollary~\ref{move} choose
an uncountable $A\subseteq P$ with infinite systems and the same unused
count. Some adjacency coordinate splits $P$ into clopen $P_0,P_1$ each
meeting $A$ uncountably. Otherwise discarding the countable side at
each coordinate leaves identical graphs. Both $A\cap P_i$ have unbounded heights.

For $\beta<\omega_1$ let $M_\beta$ consist of the finite maps on $\N$
matching $G_0$ to $G_1$ at depth $\beta$ for some $G_i\in A\cap P_i$.
The graphs may vary. By Corollary~\ref{move} each $M_\beta$ contains the empty map.
These decreasing subsets of a countable set satisfy $M_\beta=M_{\beta+1}$ for some
$\beta$. Hence each map extends within $M_\beta$ over any vertex on either side.
Build an increasing chain of such maps covering every integer in turn
in the domain and range.
In the compact product $P_0\times P_1$, each map preserves and reflects
adjacency on a nonempty closed set of pairs. These sets are nested.
At any pair in their intersection the union map is an isomorphism.
\end{proof}

\begin{proof}[Proof of the main theorem]
Lemmas~\ref{triangles}--\ref{exceptional} give the first-order assertions.
Corollary~\ref{move} bounds the count by $\aleph_1$,
Lemma~\ref{heights} attains it and Lemma~\ref{compact} gives thinness.
\end{proof}

\end{document}